\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,mathtools,amsthm,mathrsfs}
\usepackage[left=21mm,right=21mm,top=24mm,bottom=26mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{microtype,booktabs,fancyhdr,xcolor}
\usepackage{url}
\usepackage[colorlinks,linkcolor=black,citecolor=blue!40!black,urlcolor=blue!45!black,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Learning sparse quantum interactions from the optimal number of Gibbs copies},pdfauthor={Max Trivedi},pdfsubject={Preprint}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\begin{document}
\begingroup
\centering
{\LARGE\bfseries Learning sparse quantum interactions from the optimal number of Gibbs copies\par}
\vspace{1ex}
{\large Max Trivedi\par}
{\small Independent Researcher\par}
{\small\href{mailto:max@dirac.run}{max@dirac.run}\par}
\vspace{.6ex}
{\small\itshape Preprint\par}
\endgroup
\begin{abstract}
We give a polynomial-time algorithm for learning an \(n\)-qubit Hamiltonian from Gibbs states without knowing which qubits interact. The Hamiltonian is a sum of possibly noncommuting Pauli words of weights \(1\) through \(k\) with coefficients in \([-1,1]\). At most \(g\) words meet each qubit. For fixed \(k,g\) and any fixed known rational inverse temperature \(\beta>0\), the algorithm uses \(O_{k,g,\beta}(\epsilon^{-2}\log(2n/\delta))\) independent copies. With probability at least \(1-\delta\) it estimates every coefficient within \(\epsilon\) and reports no spurious terms, for \(0<\epsilon<1\) and \(0<\delta<1/2\). We prove a matching lower bound even for independent one-qubit fields, allowing collective measurements and dropping the support requirement. Our algorithm measures one copy at a time. By sampling paths of overlapping terms in the current estimate, it measures equilibrium residuals in parallel even on graphs of exponential volume growth. Coherent operations are confined to disjoint blocks of at most \((1/\epsilon)^{o(1)}\) system qubits as \(\epsilon\to0\).
\end{abstract}
\section{Learning all couplings at once}\label{sec:1}

For \(n\) independent spins, each thermal preparation provides information about all the local fields \(h_x Z_x\) at once. The field strengths are unknown and satisfy \(|h_x|\le1\). At inverse temperature \(\beta>0\), a measurement along \(Z\) yields one sample per site with mean \(-\tanh(\beta h_x)\). At fixed \(\beta\) the inverse relation has bounded derivative on the allowed range of means. We estimate each field by clipping the sample mean to that range and inverting the relation. Concentration and a union bound then show that \(O_\beta(\epsilon^{-2}\log(2n/\delta))\) independent preparations suffice to estimate every field within \(\epsilon\) with failure probability at most \(\delta\). Section \ref{sec:7.2} shows that independent fields already require this many preparations up to constant factors.

\hyperlink{Theorem:2.1}{Theorem 2.1} shows that this copy rate remains optimal for interacting spins even when the interaction graph is unknown. We fix bounds on the coefficients, the number of interactions per spin and the number of spins per interaction. Terms may use different Pauli axes at the same spin, so they need not commute. At every fixed known positive rational inverse temperature the algorithm runs in polynomial time and reports no spurious interactions on the success event. Its measurements may entangle qubits within a copy and adapt to previous outcomes.

\subsection{Learning with and without a supplied interaction list}\label{sec:1.1}

For an unknown list, Lewis, Tang and Wright \cite[Theorem 5.18 and Eq.~(5.191)]{LewisTangWright} obtain the optimal copy rate under a high-temperature condition. On an unknown graph with polynomial volume growth, Bergamaschi \cite[Definition 2.2 and Theorem 5.1]{Bergamaschi} gives a learning guarantee at every fixed positive temperature with support containment and additional logarithmic factors in the precision.

The manuscript directed by Liston \cite[Theorem 1.1]{ListonDirected} treats the unknown bounded-incidence model of \hyperlink{Theorem:2.1}{Theorem 2.1} at every fixed positive rational inverse temperature. With the coefficient bound set to one, it reports polynomial learning by product Pauli measurements, support containment and a bound on the \textbf{sum} of absolute coefficient errors for \(0<\delta<1/3\). This error criterion is stronger than the maximum error considered here.

The refinement in \cite[\S\,9.2, Eqs.~(9.5)--(9.7)]{ListonDirected} first bounds the sum of absolute errors at each site. For maximum error one could stop before summing over sites. Even for a fixed bound per site, however, the prescribed tolerance for each Pauli mean decreases as an inverse power of system size \cite[Eq.~(10.3) and table on p.~29]{ListonDirected}. The procedure leaves optimal copy complexity open \cite[\S\,12]{ListonDirected}. At every fixed known rational \(\beta>0\) we attain the optimal copy rate for maximum error in polynomial time on unknown graphs of unrestricted volume growth, allowing coherent operations within each copy.

Given a list of allowed terms with bounded overlap, Haah, Kothari and Tang \cite[Theorem 1.1]{HaahKothariTang} obtain the optimal copy rate at high temperature. Their Theorem 5.3 uses diagonal two-site terms for a lower bound with explicit temperature dependence. Bakshi, Liu, Moitra and Tang \cite[Problem 1 and Theorem 6.1]{BakshiEtAl} and Narayanan \cite[Problem 1.5 and Theorem 1.6]{NarayananFlat} give polynomial learning at every fixed temperature for such lists. For an unknown graph, allowing every possible two-spin interaction would put at least \(n-1\) Pauli words through one spin. The enlarged list can thus have unbounded overlap even when the true interactions have bounded incidence.

Known geometry can make this enlargement harmless. On an ordered chain, the list of all interactions of a fixed range has bounded overlap. Kim and García-Pintos \cite[Eq.~(3) and Theorem 1]{KimGarciaPintos} attain optimal copy and time bounds in this setting at every fixed positive temperature using Pauli measurements. For a known finite-range list on a fixed-dimensional lattice, Yang \cite[Theorem 1.1]{YangStationarity} uses coherent measurements on balls and obtains the copy rate up to logarithmic factors at fixed temperature, with an exponent linear in \(\beta\) for \(\beta\ge1\). For a known list of \(m\) such Pauli terms, Ji and Wang \cite[\S\,2.1 and Corollary 5.4]{JiWang} give a maximum-entropy estimator with a stronger Euclidean error guarantee using \(O(m/\epsilon^2)\) copies at fixed temperature and confidence.

\subsection{Local fitting and parallel measurement on rapidly growing graphs}\label{sec:1.2}

Chen, Anshu and Nguyen \cite[Eqs.~(1.3)--(1.5), Lemmas III.1--III.3 and Algorithm IV.1]{ChenAnshuNguyen} derive an identifiability equation using two trial evolutions and measure local observables in parallel. Their bound for general graphs \cite[Theorem I.1]{ChenAnshuNguyen} assumes known Pauli terms and is exponential in a polynomial of the inverse accuracy. Their lattice refinement \cite[\S\,IV.E]{ChenAnshuNguyen} and Bergamaschi's algorithm for unknown graphs \cite[Lemma 5.5 and Eqs.~(123)--(124)]{Bergamaschi} exploit a difference between two length scales. The search for a correction can stay in a fixed neighborhood even when measurements based on the current estimate require a larger one.

The procedure in \cite[\S\S\,3.3 and 9]{ListonDirected} uses Boolean selectors for possible lists of terms through one site in a sum-of-squares proof. It thresholds the fitted coefficients at each stage to keep the support inside the true list and control the error incident on each site. Our algorithm maintains both properties. The initial estimate in §\ref{sec:3} comes from applying Chen, Anshu and Nguyen's equation with Gaussian smoothing on finite neighborhoods. Each refinement in §\ref{sec:5} halves the error bound. We enumerate the possible lists through one chosen spin. Elsewhere we allow many weak trial terms and constrain their total strength at each site. For each list it then suffices to solve linear inequalities.

To show that these weak terms cannot mask an error at the chosen spin, we apply the identifiability equation to the true thermal state and a small but finite unitary rotation of it in §\ref{sec:4}. This turns approximate stationarity into a bound on the commutator arising when we linearize a temperature-dependent equilibrium equation. The linearized equation multiplies the derivative by the current error bound, so Pauli measurements at fixed accuracy suffice to estimate the derivative. The residual at the current estimate needs increasing accuracy as the fit improves, and this is where we use coherent measurements.

Dong and Leng \cite[Theorems 10--11 and Algorithm 2]{DongLeng} estimate many gradient coordinates on the same copies by sampling a radius and a color class of disjoint neighborhoods and weighting by the inverse selection probability. Their learning guarantee assumes high temperature and a supplied list of bounded overlap. The copy bound in their Theorem 10 leaves the cost of synthesizing the neighborhood measurements unspecified.

In our equilibrium equation, evolution under the current estimate can reach balls whose volumes grow exponentially with the radius. We use the integral recursion in the Lieb–Robinson bounds of Poulin \cite[Eq.~(8)]{Poulin} and Barthel and Kliesch \cite[\S\,V]{BarthelKliesch} to sample paths of overlapping interactions from the edge of a ball to its center. Ordering the interaction times divides the integration volume by the factorial of the path length. Together with Gaussian time averaging this offsets the cost of selecting disjoint regions for parallel measurement. After truncating path length and time as in §\ref{sec:6.4}, we can measure each retained contribution with a polynomial-size circuit even when the tested Pauli word extends beyond its ball.

\section{The learning model and the optimal copy bound}\label{sec:2}

The system consists of \(n\ge1\) labelled qubits with known Pauli axes. A word \(P\) is a tensor product of \(I,X,Y,Z\), with no prefactor. Write \(x\in P\) if its letter at site \(x\) is nonidentity, let \(|P|\) count such sites and let \(\mathcal P_q\) be the set of all words of weight at most \(q\), including \(I\). The unknown Hamiltonian is
\begin{equation}\label{eq:2.1}
 H=\sum_{P\in\mathcal P_k\setminus\{I\}}h_P P,\qquad
 h_P\in[-1,1],\qquad
 \#\{P\ni x:h_P\ne0\}\le g\quad\text{for all }x .
\end{equation}
The learner knows the fixed positive integers \(k,g\). For an interaction \(A\), let \(\Gamma_A\) list the words with nonzero coefficients. In the interaction graph, two distinct sites are adjacent if a word in the unknown list \(\Gamma_H\) contains both. Even with degree at most \(g(k-1)\), balls can grow exponentially with their radius.

We set \(\hbar=1\) and take the coefficient bound as our energy unit. At fixed known rational inverse temperature \(\beta>0\), the source supplies independent copies of
\[
 \rho_H=\frac{e^{-\beta H}}{\operatorname{Tr}e^{-\beta H}} .
\]
Adding a scalar to \(H\) leaves this state unchanged, so \eqref{eq:2.1} omits \(I\). The learner receives neither an interaction list nor access to evolution under \(H\). It must implement any evolution used in a measurement from its own estimates.

\par\smallskip\noindent\hypertarget{Theorem:2.1}{}\textbf{Theorem 2.1.}\enspace\ignorespaces For \(0<\epsilon<1\) and \(0<\delta<1/2\), let \(N_*\) be the least worst-case copy budget for outputting a rational list \(\widehat h\) with Hamiltonian \(\widehat H\) such that
\begin{equation}\label{eq:2.2}
 \Pr_H\!\left\{
     \max_{1\le |P|\le k}|\widehat h_P-h_P|\le\epsilon
     \quad\text{and}\quad \Gamma_{\widehat H}\subseteq\Gamma_H
       \right\}\ge 1-\delta
 \quad\text{for every }H\text{ in (2.1)}.
\end{equation}
Then
\begin{equation}\label{eq:2.3}
 N_*=\Theta_{k,g,\beta}\!\left(\epsilon^{-2}\log(2n/\delta)\right).
\end{equation}
The lower bound holds even for collective measurements without the support requirement. For the algorithm attaining the upper bound, the numbers of classical bit operations and elementary quantum gates are polynomial in \(n,1/\epsilon,\log(1/\delta)\). The algorithm measures one copy at a time with fresh ancillas and may adapt to earlier classical outcomes. Within a copy, coherent operations act on disjoint blocks, each containing at most
\begin{equation}\label{eq:2.4}
 \min\!\left\{n,\exp\!\left(\frac{C u}{\log(2+u)}\right)\right\}
 \quad\text{system qubits},\qquad u=\log(2/\epsilon).
\end{equation}

All logarithms are natural unless otherwise specified. Constants and polynomial degrees may depend on \(k,g,\beta\) and can be very large. The fixed finite set of one- and two-qubit gates specified in §\ref{sec:6} can act on arbitrary sites within a block. We round each requested tolerance down to a power of two within a factor of two of its original value. If full rational inputs must be parsed, add their encoding lengths to the time bound.

\subsection{Support containment and the strength of a correction}\label{sec:2.1}

The support guarantee in \eqref{eq:2.2} allows us to omit terms of magnitude at most \(\epsilon\). Exact support recovery would require distinguishing \(H=tZ_1\) from \(H=0\) for arbitrarily small nonzero fields. As \(t\to0\), the data from any fixed finite number of copies become indistinguishable, so even an optimal measurement cannot keep the success probability uniformly above \(1/2\).

Given a uniform coefficient estimate at accuracy \(\epsilon/2\), we can enforce containment by setting estimates of magnitude at most \(\epsilon/2\) to zero. This removes all false positives and discards only coefficients of true magnitude at most \(\epsilon\).

Enforcing containment at every stage also bounds the total correction needed at each site. For a Pauli expansion \(A=\sum_P a_P P\) define its incident strength by
\[
 J(A)=\max_x\sum_{P\ni x}|a_P|.
\]
If \(G\) has coefficient error at most \(E>0\) and \(\Gamma_G\subseteq\Gamma_H\), the normalized correction
\begin{equation}\label{eq:2.5}
 R_*=(H-G)/E
\end{equation}
has coefficients of magnitude at most one and satisfies \(J(R_*)\le g\), since only words of \(H\) contribute. A uniform error bound alone would allow small spurious coefficients to accumulate at a site. The bound on \(J(R_*)\) lets us constrain the total strength of a trial correction at every site while guessing a sparse list at just one.

\section{A first estimate from finite neighborhoods}\label{sec:3}

We construct an estimate \(G\) with no spurious terms by comparing the equilibrium equations of two trial Hamiltonians. Fix a constant \(E_0\in(0,1)\) that is a power of two. The search gives \eqref{eq:2.2} at error \(E_0\) using \(O(\log(2n/\gamma))\) copies with failure probability at most \(\gamma\). The degree of the polynomial search time can depend on \(E_0\), so in §\ref{sec:5.1} we choose \(E_0\) independently of \(\epsilon\).

For any finite Hermitian \(A\), write
\[
 \omega_A(F)=\operatorname{Tr}(\rho_A F),\qquad
 L_A F=[A,F],\qquad
 \alpha_t^A F=e^{itA}Fe^{-itA}=e^{itL_A}F .
\]
Here \(\rho_A\) is the Gibbs state at the same \(\beta\), and \(\omega=\omega_H\) denotes the expectation accessible from the source. We use \(\|\cdot\|\) for the operator norm.

\subsection{Detecting a coefficient error at one site}\label{sec:3.1}

To detect a discrepancy between a trial model \(K\) and \(H\) on a word through \(x\), we take a commutator with a suitable Pauli letter at \(x\). This eliminates all terms disjoint from \(x\). The remaining discrepancy is detectable in a thermal average because the marginal on any set \(S\) of sites satisfies
\begin{equation}\label{eq:3.1}
 (\rho_H)_S \succeq 2^{-|S|}e^{-2\beta g|S|} I_S .
\end{equation}
This marginal bound and the use of a single-site commutator to detect a coefficient also appear in \cite[Lemmas 3.3--3.4]{ListonDirected}. For a direct proof of \eqref{eq:3.1}, delete all words meeting \(S\), changing \(H\) in norm by at most \(g|S|\). Let \(e_j,v_j\) be the energies and eigenvectors of the resulting Hamiltonian on the complement. For each unit vector \(v\) on \(S\), Jensen's inequality applied to the spectral measure of \(H\) gives
\[
 \langle v\otimes v_j,e^{-\beta H}v\otimes v_j\rangle
       \ge e^{-\beta(e_j+g|S|)} .
\]
Summing over \(j\) bounds the numerator of the marginal from below. Eigenvalue perturbation gives the upper bound \(2^{|S|}e^{\beta g|S|}\sum_j e^{-\beta e_j}\) on the partition function, proving \eqref{eq:3.1}.

The commutator argument applies to any interaction \(D\) of weight at most \(k\) with at most \(2g\) nonzero words through \(x\). This includes \(D=H-K\) when \(K\) satisfies \eqref{eq:2.1}. Write \(D=\sum_P d_P P\) and suppose \(s=\max_{P\ni x}|d_P|>0\). Take a one-site Pauli \(B\) at \(x\) that anticommutes with a maximizing word. In \(X=[D,B]\), distinct contributing words remain distinct upon multiplication by \(B\). Thus one coefficient of \(X\) has magnitude \(2s\), and the sum of all coefficient magnitudes is at most \(4gs\). The contributing words together occupy at most \(2gk\) sites. By \eqref{eq:3.1} and Pauli orthogonality for the normalized trace,
\begin{equation}\label{eq:3.2}
 \omega(X^*X)\ge c_0s^2,\qquad c_0=4e^{-4\beta g^2 k}.
\end{equation}
Multiplying by \(B\) preserves the weight of each contributing word because its letter at \(x\) anticommutes with \(B\). Expanding \(X^*\) in \eqref{eq:3.2} and using the coefficient sum bound gives
\begin{equation}\label{eq:3.3}
 \max_{Q\in\mathcal P_k}|\omega(QX)|\ge c_0s/(4g).
\end{equation}
We can search for \(Q\) among just \(O_k(n^k)\) words, but \(X=[H-K,B]\) involves the unknown coefficients.

\subsection{A test using two trial models}\label{sec:3.2}

We test each candidate against a second trial model using the identifiability equation of Chen, Anshu and Nguyen \cite[Lemmas III.1--III.3]{ChenAnshuNguyen} in the frequency domain. The test mean vanishes when the candidate is correct and recovers the discrepancy in \eqref{eq:3.3} when the comparison model is correct. Let \(A,K\) denote the Hermitian comparison model and candidate, respectively. Decompose \(Y=\sum_u Y_{-u}\) and \(B=\sum_v B_v\) so that
\(L_A Y_{-u}=-uY_{-u}\) and \(L_K B_v=v B_v\). The frequencies \(-u,v\) are energy differences in the respective eigenbases. Write \(Y'=e^{-\beta L_A}Y\) and define
\begin{equation}\label{eq:3.4}
 \begin{split}
 m(z)&=\frac{z}{1-e^{-\beta z}},\qquad m(0)=1/\beta,\\
 T_{A,K}(Y,B)&=\sum_{u,v}
  \left(m(u-v)Y_{-u}B_v-m(v-u)B_vY'_{-u}\right).
 \end{split}
\end{equation}
The choice of multiplier gives two identities
\begin{equation}\label{eq:3.5}
 \omega_K(T_{A,K})=0,\qquad
 \omega_A(T_{A,K})=\omega_A(Y[A-K,B]).
\end{equation}
To see the correspondence, take \(H=A\), \(H'=K\), probe \(B\) and \(O^\dagger=\rho_A^{1/2}Y\rho_A^{-1/2}\) in their Lemma III.1. Their inner product then gives \(\langle O,F\rangle_{\rho_A}=\omega_A(YF)\). Multiplication by \(-2/\beta\) removes their prefactor and reverses the commutator \([B,A-K]\). For \(z=u-v\) and \(\nu=\beta z/2\), the joint time phase is \(e^{-i\nu t}\). Their filter \(\widehat g(\nu)=-\nu/(2\sinh\nu)\) and Gibbs conjugations give the two multipliers before subtraction,
\[
 -\frac{2}{\beta}\widehat g(\nu)
 \left(e^{\beta(u-v)/2},e^{\beta(u+v)/2}\right)
 =\left(m(z),e^{\beta u}m(-z)\right),
\]
with the values at zero given by continuity. These multiply \(Y_{-u}B_v\) and \(B_vY_{-u}\), respectively, in \eqref{eq:3.4}.

The first identity in \eqref{eq:3.5} is the cancellation noted after their proof of Lemma III.1. To check it directly, move \(B_v\) through the Gibbs factor of \(K\) by cyclicity. The resulting factor \(e^{-\beta v}\) combines with \(Y'_{-u}=e^{\beta u}Y_{-u}\) to cancel the first term since \(m(-z)=e^{-\beta z}m(z)\). In the state of \(A\), cycling \(Y'_{-u}\) instead gives \(\omega_A(B_vY'_{-u})=\omega_A(Y_{-u}B_v)\). The difference of the two multipliers is then \(u-v\). To recover the commutator in \eqref{eq:3.5}, expand the stationarity identity \(\omega_A(L_A(Y_{-u}B_v))=0\) to get
\(\omega_A(Y_{-u}L_A B_v)=u\,\omega_A(Y_{-u}B_v)\), proving the second identity.

Chen, Anshu and Nguyen \cite[Lemma III.4]{ChenAnshuNguyen} truncate the Gaussian-smeared frequencies of \(B\) under \(K\). Here we control the imaginary-time factor in \(Y'\) by smoothing the Pauli word \(Q\) from \eqref{eq:3.3} under the comparison model \(A\). Set
\[
 Y=f_\sigma(L_A)Q,\quad f_\sigma(z)=e^{-\sigma^2z^2/2},\quad
 p_\sigma(t)=\frac{e^{-t^2/(2\sigma^2)}}{\sqrt{2\pi}\sigma}.
\]
By the Gaussian Fourier transform, \(Y,O^\dagger,Y'\) are integrals of \(\alpha_t^A Q\) against \(p_\sigma(t)\), \(p_\sigma(t-i\beta/2)\) and \(p_\sigma(t-i\beta)\), respectively. All three weights are absolutely integrable for fixed \(\sigma>0\). For \(A=H\), the bound \(\|[H,Q]\|\le 2gk\) implies \(\|Y-Q\|\le 2gk\sigma\). Since \(\|X\|\le4gs\) in \eqref{eq:3.3}, we may fix \(\sigma\) small enough to retain at least half the lower bound there. By \eqref{eq:3.5} this gives
\begin{equation}\label{eq:3.6}
 \max_{Q,B}|\omega(T_{H,K}(f_\sigma(L_H)Q,B))|
       \ge c s,\qquad c=c_0/(8g)
\end{equation}
for every \(K\) satisfying \eqref{eq:2.1}, where \(Q\in\mathcal P_k\), \(B\) ranges over the three letters at \(x\), and \(s\) is the largest discrepancy through \(x\).

\subsection{Approximating the test by bounded-weight observables}\label{sec:3.3}

The search in §\ref{sec:3.4} requires an approximation to \eqref{eq:3.4} on fixed neighborhoods of the input words. We first approximate the test uniformly by a Pauli sum of bounded weight and bounded absolute coefficient sum. This step works for bounded interactions, whose weight and incident strength \(J\) are bounded independently of \(n\). It also applies to the many weak terms allowed in §\ref{sec:4}. To bound the size of the neighborhoods we will use the stronger incidence condition in \eqref{eq:2.1}.

To express \eqref{eq:3.4} using real-time evolutions, divide \(m(\pm z)\) by \((1+z^2)^2\). Each quotient and its first two derivatives are integrable since \(m\) is smooth at zero, grows at most linearly and has bounded first and second derivatives. Fourier inversion and two integrations by parts express each quotient as
\(\int_{\mathbb R} b_\pm(t)e^{itz}\,dt\) with \(|b_\pm(t)|\le C/(1+t^2)\). At \(z=u-v\), the phase evolves both factors for time \(-t\) in their respective models.

Restoring the factor \((1+(u-v)^2)^2\) requires powers of \(u,v\) of order at most four. They act as the corresponding powers of \(-L_A\) and \(L_K\) on the two factors. Since each generator commutes with its own evolution, we may apply these powers to \(Q,B\) before integrating.

To control approximation errors under these repeated commutators, measure the variation of an operator \(F\) at a site by its commutator \(\partial_{x,U}F=[F,U_x]\) with a single-site Pauli. Sum the norms of these variations and their iterates over sites, writing
\[
 M_j(F)=\sum_{x_1,\ldots,x_j}\max_{U_1,\ldots,U_j}
       \|\partial_{x_1,U_1}\cdots\partial_{x_j,U_j} F\|,\qquad
 N_p(F)=\sum_{j=0}^p M_j(F),
\]
where \(M_0(F)=\|F\|\) and repeated sites are included. For fixed \(p\) and Hermitian \(A\) of weight at most \(k\),
\begin{equation}\label{eq:3.7}
 \begin{split}
 N_p(L_A F)&\le C_p J(A)N_{p+1}(F),\\
 N_p(\alpha_t^A F)&\le e^{C_pJ(A)|t|}N_p(F),\\
 N_p(FG)&\le C_p N_p(F)N_p(G).
 \end{split}
\end{equation}
Here \(C_p\) may also depend on \(k\).

For the first bound, expand the derivatives of \([A,F]\) by the product rule. If \(l\) of the \(j\) derivatives act on \(a_P P\), at most \(k^l\) choices of their sites give a nonzero result, each a Pauli product on the same support with scalar of magnitude at most \(2^l|a_P|\). Expand its commutator with the differentiated \(F\) one letter at a time. A letter at \(y\) gives one more derivative of \(F\). Apart from the fixed factors just counted, the total coefficient magnitude at that site is at most \(\sum_{P\ni y}|a_P|\le J(A)\). Summing over \(y\) and the remaining sites contributes \(M_{j-l+1}(F)\). This argument allows complex coefficients of \(A\).

In the evolution equation for a differentiated observable, the terms with \(l=0\) form the homogeneous part, whose propagator preserves operator norm. The remaining terms use derivatives of order \(j-l+1\le j\), so integration and Grönwall's inequality give the second bound. The third follows from the product rule.

We use \eqref{eq:3.7} to control the error of truncating an evolution even when further commutators follow it. Start with bounded-weight words and apply any fixed sequence of products, bounded-time evolutions and commutators with bounded interactions, using Hermitian generators for the evolutions. At any fixed positive tolerance and fixed \(p\), a Pauli sum approximates the result in \(N_p\) with both maximum weight and absolute coefficient sum bounded independently of \(n\).

For the evolution of a word of weight \(q\), the order \(j\) Taylor term of \(\alpha_t^A\) has absolute coefficient sum at most
\[
 \frac{(2J(A)|t|)^j}{j!}\prod_{h=0}^{j-1}(q+hk).
\]
At each step only interactions meeting the current word contribute, giving the product in this bound. After \(j\) steps the weight is at most \(q+jk\), so to bound the term in \(N_p\) we multiply by at most \(C_p(1+q+jk)^p\). Split the time into a fixed number of steps with \(2J(A)k|t_{\rm step}|<1/2\). For each fixed starting weight the Taylor tail then tends uniformly to zero. Truncate at each step using the weight and coefficient sum from the preceding step. For the full sequence of operations, \eqref{eq:3.7} propagates the errors if we allow one extra derivative order for each remaining generator.

For the test \eqref{eq:3.4}, the bounds in \eqref{eq:3.7} control the operator norms after applying the generator powers. Subsequent evolutions preserve these norms. We can thus truncate the Fourier and Gaussian integrals with arbitrarily small operator norm error, uniformly in the system size. On the remaining compact domains we use the Pauli approximations above. Integration preserves the uniform bound on absolute coefficient sums.

For models satisfying \eqref{eq:2.1}, each Taylor commutator extends the support by at most one graph step. Restricting to a sufficiently large fixed ball about the input support leaves the truncated expressions unchanged, so they approximate both the full and restricted evolutions. Thus the \(K\) factor requires only a fixed neighborhood of \(x\) in \(K\), uniformly in \(A,Q\). The \(A\) factor requires only fixed neighborhoods of the sites of \(Q\) in \(A\), uniformly in \(K,B\).

By \eqref{eq:2.1} these neighborhoods have bounded volume. The truncated expressions are polynomials of bounded degree in a bounded number of coefficients on a compact cube, so for any prescribed additional error we can choose one rounding grid for every ball.

The bounds are effective. On compact intervals \eqref{eq:3.7} controls the time derivatives of the evolved words. The Fourier kernels have bounded first derivatives because the quotients multiplied by \(z\) are integrable. Thus a fixed quadrature suffices. To evaluate the kernels to fixed accuracy, truncate their defining integrals using the tail bounds for the quotients and integrate the remaining smooth functions.

\subsection{Testing finite models on a common set of copies}\label{sec:3.4}

Choose a rational \(\tau>0\) with \(5\tau<cE_0/4\). At each \(x\), enumerate candidates \(K\) satisfying \eqref{eq:2.1} on at most a fixed number of qubits, with coefficients on a fixed rational grid in \([-1,1]\) containing zero. Test each \(K\) by \eqref{eq:3.4} for all \(Q\in\mathcal P_k\), all \(B\) at \(x\) and all comparison models \(A\) from the same collection. The models may have different supports.

By §\ref{sec:3.3} we can choose the support bound and grid so that replacing \(K=H\) by its rounded truncation around \(x\) changes the test by at most \(\tau\) in norm, uniformly over all comparisons. Require the same accuracy when replacing \(A=H\) by its rounded truncation around the support of \(Q\). One truncation of \(K\) must work for every test at \(x\), whereas the truncation of \(A\) may depend on \(Q\). With support bound \(v\), enumerating all sets of qubit labels gives only \(O(n^v)\) models. The unknown graph enters only in the proof that the collection contains good candidates.

Each test on these finite models uses a fixed number of sites and has a bounded Pauli expansion. To estimate the real and imaginary parts of all test means from the same copies, measure each qubit independently in the \(X,Y,Z\) bases with probabilities \(1/2,1/4,1/4\). For a word \(P\), return zero if any basis on its support fails to match the corresponding letter. Otherwise return the product of the measured signs on the support divided by the probability of a match. Conditional on a match the product has mean \(\omega(P)\), so the estimator is unbiased and bounded by \(4^{|P|}\). For any fixed maximum weight, Hoeffding's inequality and a union bound therefore give simultaneous estimates of all word means to accuracy \(b\in(0,1)\) with
\begin{equation}\label{eq:3.8}
 O\!\left(b^{-2}\log(2n/\gamma)\right)
\end{equation}
copies at failure probability \(\gamma\). Here a sufficiently small constant \(b\), together with fixed-precision computation of the finite expansions, makes the error in every complex test mean at most \(\tau\).

Accept \(K\) if all its empirical test means have magnitude at most \(3\tau\). On the simultaneous accuracy event, the rounded truncation of \(K=H\) about \(x\) passes by the first identity of \eqref{eq:3.5}. Conversely, take any passing \(K\). For each \(Q\), use the comparison model \(A\) obtained by truncating and rounding \(H\) around the support of that word. Adding the empirical and truncation errors to the acceptance threshold bounds the left side of \eqref{eq:3.6} by \(5\tau\). Every discrepancy through \(x\) is then at most \(E_0/4\).

Select one passing model per site. For each word take the coefficient from the model at the lowest-index site of its support, treating absent coefficients as zero. Setting coefficients of magnitude at most \(E_0/4\) to zero removes every spurious term and leaves error at most \(E_0/2\). We start refinement with the looser bound \(E_0\).

\section{Identifying a local correction from equilibrium constraints}\label{sec:4}

Each refinement starts from an estimate \(G\) with error at most \(E\le E_0\) and \(\Gamma_G\subseteq\Gamma_H\). A candidate normalized correction \(R\) must make the observed state approximately stationary under \(G+ER\). Each bounded-weight word \(P\) gives a linear constraint
\[
 \omega(i[G+ER,P])\simeq 0 .
\]
The true correction \(R_*\) in \eqref{eq:2.5} satisfies this constraint exactly. Since every multiple of \(H\) preserves the state, we use a second, temperature-dependent equation to fix the scale. Together the two constraints let us detect errors at one site even when the trial correction has many weak terms elsewhere.

\subsection{A temperature-dependent equation}\label{sec:4.1}

Write \(p=p_1\) and \(f=f_1\) for the unit-variance Gaussian density and its Fourier transform from §\ref{sec:3.2}. For \(B\) a letter at \(x\) and \(Q\in\mathcal P_k\), define
\begin{equation}\label{eq:4.1}
 S_A(Q,B)=\int_{\mathbb R}
 \left[p(t)\,\omega(Q\alpha_t^A B)
       -p(t+i\beta)\,\omega((\alpha_t^A B)Q)\right]dt .
\end{equation}
The shift \(+i\beta\) in the second Gaussian gives the Fourier multiplier \(e^{\beta z}f(z)\). The sign is opposite to that in §\ref{sec:3.2} because we now cycle a shifted factor from left to right. For \(A=H\) the identity
\begin{equation}\label{eq:4.2}
 \omega((e^{\beta L_H}F)Q)=\omega(QF)
\end{equation}
follows from trace cyclicity. Apply it with \(F=f(L_H)B\) to obtain \(S_H=0\).

To constrain \(R\), we linearize \(S_{G+ER}=0\), holding the measured state fixed. Denote directional derivatives by \(S'_A[D]\) and \(S''_A[D,F]\), suppressing \(Q,B\) when convenient. Uniformly for bounded interactions,
\begin{equation}\label{eq:4.3}
 |S'_A[D]|\le C J(D),\qquad
 |S''_A[D,F]|\le C J(D)J(F).
\end{equation}
Indeed, the derivative of the evolved letter is
\begin{equation}\label{eq:4.4}
 \left.\frac{d}{dz}\alpha_t^{A+zD} B\right|_{z=0}
    =i\int_0^t\alpha_{t-s}^A L_D\alpha_s^A B\,ds .
\end{equation}
A second differentiation gives two integrals over ordered times, one for each order of insertion of \(L_D,L_F\). By \eqref{eq:3.7} the integrands for the first and second derivatives are bounded in norm by \(Ce^{C|t|}\) times the corresponding strengths, using \(N_1(B)\) and \(N_2(B)\), respectively. Both Gaussian weights in \eqref{eq:4.1} absorb this growth and the volumes of the time integrals, justifying differentiation under the integral and proving \eqref{eq:4.3}.

For known \(G\) satisfying \eqref{eq:2.1}, we can approximate \(S'_G[R]\) to any fixed accuracy. The approximation is linear in \(R\) and uniform over all \(R\) of weight at most \(k\) with \(J(R)\le2g\). First truncate the Gaussian tails using \eqref{eq:4.3} and its proof. On the remaining compact region, one more commutator in \eqref{eq:3.7} bounds first time derivatives, so a fixed quadrature suffices.

At each node approximate the inner evolution in \eqref{eq:4.4} in \(N_1\) before inserting \(L_R\). On a word of weight \(q\) the insertion produces a Pauli sum with absolute coefficient sum at most \(2qJ(R)\), even if many weak terms meet the word. Approximating the outer evolution on these words as in §\ref{sec:3.3} keeps the absolute coefficient sum uniformly bounded over all allowed \(R\). One table of bounded-weight Pauli means at fixed accuracy therefore suffices for every \(R\). Choosing the truncations and quadrature independently of \(R\) preserves linearity.

\subsection{From approximate stationarity to a commutator bound}\label{sec:4.2}

To see what the two constraints reveal, compare the true correction \(R_*\) with a trial \(R\) satisfying \(J(R)\le2g\). For either correction \(R_0\), the residuals
\[
 \omega(i[G+E R_0,P])\quad\text{and}\quad
 S_G(Q,B)+E S'_G[R_0]\,(Q,B)
\]
should be small compared with \(E\). If both corrections pass these tests, subtracting their residuals and dividing by \(E\) shows that \(\omega([D,P])\) and \(S'_G[D]\) are small for \(D=R-R_*\). Since \(J(D)\le3g\) and \(J(H-G)\le gE\), \eqref{eq:4.3} also makes \(S'_H[D]\) small for sufficiently small \(E\).

When \(D\) commutes with \(H\), the integrand in \eqref{eq:4.4} at \(H\) reduces to \(\alpha_t^H[D,B]\), isolating the terms through \(x\). In general, moving the insertion through the evolution introduces \([D,H]\). \hyperlink{Lemma:4.1}{Lemma 4.1} controls the resulting thermal averages for bounded-weight words. \hyperlink{Lemma:4.2}{Lemma 4.2} extends that control to the time integral in the derivative.

\par\smallskip\noindent\hypertarget{Lemma:4.1}{}\textbf{Lemma 4.1.}\enspace\ignorespaces Fix a weight \(q\) and \(b>0\). There are an integer \(w\) and \(\lambda>0\), independent of \(n\), with the following property. Let \(D\) be Hermitian of weight at most \(k\) with \(J(D)\le3g\). If
\begin{equation}\label{eq:4.5}
 |\omega([D,P])|\le\lambda\quad(P\in\mathcal P_w),
\end{equation}
then for all \(Q,B\in\mathcal P_q\),
\begin{equation}\label{eq:4.6}
 |\omega(Q[[D,H],B])|\le b .
\end{equation}
The same bound holds with the two outer factors reversed.

\textbf{Proof.} We compare \(\omega\) with its rotation under \(D\) using the test \eqref{eq:3.4}. Differentiating the Fourier representation directly would introduce propagation bounds growing exponentially in time. By keeping the rotation parameter \(r\) fixed we can control the tails with the integrable kernel, then expand only a local commutator.

First suppose \(Z\) admits approximations in norm to any fixed tolerance by Pauli sums of bounded weight and bounded absolute coefficient sum, uniformly in \(n\) and \(D\). For \(|r|\le1\), \eqref{eq:4.5} lets us make
\begin{equation}\label{eq:4.7}
 |\omega(Z)-\omega(\alpha_{-r}^D Z)|
\end{equation}
smaller than any prescribed positive constant by taking \(w\) large and \(\lambda\) small. Approximate \(Z\) to error \(\xi\) by a sum with absolute coefficient sum at most \(C_0\). This costs at most \(2\xi\) in \eqref{eq:4.7}. For each word \(P_0\) in the sum, integrate the derivative of \(\omega(\alpha_{-s}^D P_0)\) between 0 and \(r\).

Approximate the evolved word in \(N_1\) to error \(\xi'\) by §\ref{sec:3.3}, with absolute coefficient sum at most \(C_1\). After applying \(L_D\), the error is at most \(C J(D)\xi'\) by \eqref{eq:3.7}. Once \(w\) covers the weights in this second approximation, \eqref{eq:4.5} bounds the remaining integrand by \(C_1\lambda\). Thus \eqref{eq:4.7} is at most \(2\xi+C_0|r|(C J(D)\xi'+C_1\lambda)\). Choose \(\xi\) first, then \(\xi'\), then \(w,\lambda\). These choices are uniform even if \(Z\) depends on \(D\).

Take \(K=\alpha_r^D H\) and \(Z=T_{H,K}(f_\sigma(L_H)Q,B)\) from \eqref{eq:3.4}. Although the rotated interaction \(K\) may have large weight, the Fourier representation in §\ref{sec:3.3} uses the \(K\) factor only in the form
\[
 L_K^j\alpha_t^K B
   =\alpha_r^D\alpha_t^H L_H^j\alpha_{-r}^D B,\qquad 0\le j\le4 .
\]
By \eqref{eq:3.7}, \(\|L_H^j\alpha_{-r}^D B\|\le C N_j(\alpha_{-r}^D B)\le C'\) for \(|r|\le1\). The two remaining evolutions preserve this bound at every \(t\), which controls the time tails. For bounded times the right side admits the bounded-weight approximations of §\ref{sec:3.3}, as required for \eqref{eq:4.7}.

Now \(\rho_K=\alpha_r^D\rho_H\), so \(\omega(\alpha_{-r}^D Z)=\omega_K(Z)=0\). By \eqref{eq:3.5} the difference in \eqref{eq:4.7} is exactly
\begin{equation}\label{eq:4.8}
 \left|\omega\!\left(f_\sigma(L_H)Q\,[H-\alpha_r^D H,B]\right)\right|.
\end{equation}
We can now expand just the local commutator in \eqref{eq:4.8} in powers of \(r\). In operator norm,
\begin{equation}\label{eq:4.9}
 [H-\alpha_r^D H,B]=-ir[[D,H],B]+O(r^2)
\end{equation}
uniformly in \(n\). Indeed, the second derivative has norm
\(\|[[D,[D,H]],\alpha_{-r}^D B]\|\). For interactions \(D_1,D_2\) of weights at most \(q_1,q_2\), their commutator has weight at most \(q_1+q_2\) and incident strength at most \(2(q_1+q_2)J(D_1)J(D_2)\). To see the strength bound at a given site, fix a term containing that site and sum over terms of the other interaction meeting its support. Either member of an overlapping pair can contain the site. Applying this bound twice controls the strength of \([D,[D,H]]\). The first inequality in \eqref{eq:3.7}, valid also for complex coefficients, thus bounds the second derivative by \(C N_1(\alpha_{-r}^D B)\), which is uniformly bounded for \(|r|\le1\).

Choose \(r>0\) sufficiently small that after division by \(r\) the remainder contributes at most \(b/3\), using \(\|f_\sigma(L_H)Q\|\le1\). The bound on the local commutator and \(\|f_\sigma(L_H)Q-Q\|\le 2gq\sigma\) let us choose \(\sigma>0\) so that replacing the filtered \(Q\) by \(Q\) in the leading term costs at most \(b/3\). With these choices fixed, take \(w,\lambda\) in \eqref{eq:4.7} to make \eqref{eq:4.8} smaller than \(rb/3\). This gives \eqref{eq:4.6}, and taking adjoints gives the reverse order. \(\square\)

\subsection{Moving the insertion to time zero}\label{sec:4.3}

The derivative of \eqref{eq:4.1} involves thermal averages of evolved observables. The bounded-weight approximations of §\ref{sec:3.3} let us apply \eqref{eq:4.6} inside these averages and move the commutator in \eqref{eq:4.4} to time zero. This isolates the discrepancies through the chosen site up to a small error.

\par\smallskip\noindent\hypertarget{Lemma:4.2}{}\textbf{Lemma 4.2.}\enspace\ignorespaces For each \(a>0\) we may choose \(w,\lambda\) in \eqref{eq:4.5} so that, for all \(D\) as in \hyperlink{Lemma:4.1}{Lemma 4.1} satisfying \eqref{eq:4.5},
\begin{equation}\label{eq:4.10}
 \left|S'_H[D]\,(Q,B)+\beta\,\omega\!\left(Q f(L_H)[D,B]\right)\right|
       \le a
\end{equation}
for all the pairs in \eqref{eq:4.1}.

\textbf{Proof.} Differentiating the integrand in \eqref{eq:4.4} with respect to the insertion time and integrating back from zero gives
\[
 \alpha_{t-s}^H L_D\alpha_s^H B-\alpha_t^H L_D B
    = i\int_0^s\alpha_{t-u}^H L_{[D,H]}\alpha_u^H B\,du .
\]
We need to bound this difference in both averages in \eqref{eq:4.1}. Truncate \(t\) to a fixed interval as in \eqref{eq:4.3}, including the term with insertion at zero. There, stationarity moves \(\alpha_{t-u}^H\) on the right onto \(Q\) as \(\alpha_{u-t}^H\). Approximate the evolved \(Q\) in norm and \(\alpha_u^H B\) in \(N_1\). Since \([D,H]\) has bounded incident strength, \eqref{eq:3.7} controls the error after taking the commutator.

Both approximations have bounded weight and absolute coefficient sums. Apply \hyperlink{Lemma:4.1}{Lemma 4.1} at this weight, choosing \(b\) small enough to absorb the coefficient sums, the two ordered time integrals and the integral of the absolute Gaussian weights. The reverse order in the lemma covers the second average. This makes the integrated error arbitrarily small with choices uniform on the truncated domain.

With the insertion at zero, \eqref{eq:4.4} reduces to \(it\alpha_t^H[D,B]\). The two Fourier multipliers in \eqref{eq:4.1} become \(f'(z)\) and \(e^{\beta z}(f'(z)+\beta f(z))\). Equation \eqref{eq:4.2} cancels the \(f'\) terms, leaving \(-\beta\,\omega(Q f(L_H)[D,B])\) up to the chosen error. \(\square\)

\subsection{A lower bound after Gaussian filtering}\label{sec:4.4}

To extract a coefficient bound from \eqref{eq:4.10}, we require that the interaction \(D\) have weight at most \(k\) and at most \(2g\) words through \(x\), with maximum coefficient magnitude \(s\) there. For \(s>0\) choose \(B\) and \(X=[D,B]\) as in §\ref{sec:3.1}. The unfiltered signal satisfies \(\omega(X^*X)\ge c_0s^2\). To see how much survives the filter \(f(L_H)\), we bound the mass at large energy differences.

In an eigenbasis of \(H\) with energies \(e_i\), place mass \((\rho_H)_{jj}|X_{ij}|^2\) at each gap \(e_i-e_j\). The resulting measure has total mass \(\omega(X^*X)\). Its second moment equals \(\omega([H,X]^*[H,X])\le\|[H,X]\|^2\), and
\[
 \|[H,X]\|\le 2kg\,(4gs)
\]
by the coefficient sum in §\ref{sec:3.1}. The mass outside \([-M,M]\) is therefore at most \((8kg^2s/M)^2\). Choose \(M\ge8kg^2\sqrt{2/c_0}\) independently of \(s\). The mass inside the interval is then at least \(c_0s^2/2\). Integrating \(f\) against this measure gives
\[
 \omega(X^* f(L_H)X)\ge e^{-M^2/2} c_0s^2/2 .
\]
Expanding \(X^*\) again gives, with \(c_*=\beta e^{-M^2/2}c_0/(8g)\),
\begin{equation}\label{eq:4.11}
 \max_{B\text{ at }x,\ Q\in\mathcal P_k}
  \left|\beta\,\omega\!\left(Q f(L_H)[D,B]\right)\right|
       \ge c_*s .
\end{equation}
This also holds for \(s=0\). Only this last detection step requires a bound on the number of words of \(D\) through \(x\). At all other sites a bound on incident strength suffices, so we can fit one site without enumerating the rest of the unknown graph.

\section{Halving the error by fitting one site at a time}\label{sec:5}

To halve the error from \(E\) to \(E/2\), we fit the linearized equation at each site. By \eqref{eq:4.3} constant accuracy suffices for the derivative because it is multiplied by the current error bound. The residual \(S_G\) needs accuracy proportional to \(E\). Only this estimate calls for measurements beyond bounded-weight words.

\par\smallskip\noindent\hypertarget{Proposition:5.1}{}\textbf{Proposition 5.1.}\enspace\ignorespaces Let \(G\) be any known rational Hamiltonian satisfying \eqref{eq:2.1}. For any state supplied in independent copies, all values \(S_G(Q,B)\) in \eqref{eq:4.1}, with \(\omega\) the supplied expectation, can be estimated to simultaneous complex error \(\eta\in(0,1)\) with probability at least \(1-\gamma\), \(0<\gamma<1\), using
\begin{equation}\label{eq:5.1}
 O\!\left(\eta^{-2}\log(2n/\gamma)\right)
\end{equation}
copies. The single-copy operation and computation bounds of \hyperlink{Theorem:2.1}{Theorem 2.1} apply with \(\eta,\gamma\) in place of \(\epsilon,\delta\), allowing also polynomial dependence on the coefficient bit lengths of \(G\).

Section \ref{sec:6} proves \hyperlink{Proposition:5.1}{Proposition 5.1}. Its uniformity over \(Q\in\mathcal P_k\) matters because a missing word may connect spins in distinct components of the fitted graph.

\subsection{Accuracy required of the initial estimate and the measurements}\label{sec:5.1}

Choose rational \(a\in(0,\min(1,c_*/80))\) using \eqref{eq:4.11}, then \(w\ge1\) and rational \(\lambda>0\) from \hyperlink{Lemma:4.2}{Lemma 4.2}. Suppose \(G\) satisfies \eqref{eq:2.1}, contains no spurious terms and has error at most \(E\). Every point on the segment from \(G\) to \(H\) has incident strength at most \(g\). Since \(H-G=E R_*\) with \(J(R_*)\le g\), Taylor's formula and \eqref{eq:4.3} give
\begin{equation}\label{eq:5.2}
 \left|S_G/E+S'_G[R_*]\right|\le CE,\qquad
 \left|S'_G[D]-S'_H[D]\right|\le CE\quad (J(D)\le3g).
\end{equation}
The first estimate uses \(S_H=0\). Both hold for every test pair, and all directions here have weight at most \(k\). Choose the power of two \(E_0\) in §\ref{sec:3} small enough that both right sides are at most \(a/4\) whenever \(E\le E_0\).

At each refinement use fresh copies and split the failure allowance \(\gamma\) equally among three estimates.

\begin{itemize}
\item For \(P\in\mathcal P_w\), approximate \(\omega(i[G/E+R,P])\) to error at most \(\lambda/4\), uniformly for \(J(R)\le2g\). Use \eqref{eq:3.8} through weight \(w+k\) at precision \(c'E\) with sufficiently small fixed \(c'>0\). This suffices because the absolute coefficient sum of the commutator is at most \(2w(g/E+2g)\).
\item Use \hyperlink{Proposition:5.1}{Proposition 5.1} with \(\eta=Ea/8\) to estimate \(S_G\).
\item By §\ref{sec:4.1} and \eqref{eq:3.8}, approximate \(S'_G[R]\) to complex error at most \(a/8\) uniformly for \(J(R)\le2g\). Use rational time nodes and truncated Taylor polynomials. Round the real and imaginary parts of each quadrature weight to rationals before summing. The uniform bound on absolute coefficient sums at each node lets us divide the fixed tolerance between rounding and uncertainty in the Pauli means.
\end{itemize}

Hats denote empirical estimates. The first estimate is affine in the trial coefficients and the third is linear. Entrywise control of the Pauli means makes both estimates valid for all allowed trials, even those chosen from the data. Together the three estimates use \(O(E^{-2}\log(2n/\gamma))\) copies. Assume for the rest of this section that the data meet their error bounds.

\subsection{Feasibility and accuracy at the chosen site}\label{sec:5.2}

At site \(x\), guess at most \(g\) words through \(x\), including every such word of \(\Gamma_G\). Expand \(R\) in nonidentity words of weight at most \(k\) with real coefficients. Set coefficients on words through \(x\) outside the guess to zero. All other coefficients are free, including those on words disjoint from \(x\), even if many meet the same site. Impose
\[
 |r_P|\le1,\qquad J(R)\le2g.
\]
Here \(r_P\) is the coefficient of \(P\) in \(R\). The factor two gives the slack needed for a finite search. We also require
\begin{equation}\label{eq:5.3}
 \begin{aligned}
 |\widehat\omega(i[G/E+R,P])| &\le \lambda/2
       &&(P\in\mathcal P_w),\\
 \big|\widehat S_G(Q,B)/E+\widehat S'_G[R]\,(Q,B)\big|_{\rm rect}
       &\le a &&(Q\in\mathcal P_k,\ B\text{ at }x),
 \end{aligned}
\end{equation}
where \(|z|_{\rm rect}=\max(|\operatorname{Re}z|,|\operatorname{Im}z|)\). Separating signs and components gives linear inequalities. For each incident sum it suffices to check the inequality given by the signs of the current coefficients.

For the true list through \(x\), the point \(R_*\) lies in the coefficient box and its incident sums are at most \(g\). The left side of the first row of \eqref{eq:5.3} is at most \(\lambda/4\) since \(G/E+R_*=H/E\). In the second row, \eqref{eq:5.2} and the data error bounds give at most \(a/4+a/8+a/8=a/2\). Thus all constraints except the box and prescribed zeros have slack at least
\begin{equation}\label{eq:5.4}
 \zeta=\min(g,\lambda/4,a/2)>0 .
\end{equation}

Conversely, if \(R\) satisfies the constraints for any guess, let \(D=R-R_*\). Then \(J(D)\le3g\) and at most \(2g\) of its words meet \(x\). The first row of \eqref{eq:5.3}, the estimation error bound in §\ref{sec:5.1} and exact stationarity under \(H\) give \(|\omega([D,P])|\le3\lambda/4\). In the second row, converting to complex modulus and adding the two data errors gives
\[
 |S_G/E+S'_G[R]|\le \sqrt2\,a+a/4
\]
at \(x\). Subtracting the residual for the true correction and applying both bounds in \eqref{eq:5.2} gives \(|S'_H[D]|\le(\sqrt2+3/4)a<3a\) at \(x\). By \eqref{eq:4.10} and \eqref{eq:4.11},
\begin{equation}\label{eq:5.5}
 c_*\max_{P\ni x}|d_P|\le4a,\qquad
 \max_{P\ni x}|d_P|<1/8 .
\end{equation}
Thus every passing solution is accurate at the chosen site, even if the guessed list misses some true terms.

\subsection{Finding a feasible correction in polynomial time}\label{sec:5.3}

There are at most \((1+|\mathcal P_k|)^g\) guesses per site. The slack in \eqref{eq:5.4} bounds the number of steps needed to find a passing point on the true guess. We impose the same polynomial limit on every guess.

For each guess, let \(r\) be the vector of \(M\le|\mathcal P_k|\) free coefficients in the cube. On the true guess let \(r_*\) be the corresponding vector for the normalized correction in \eqref{eq:2.5}. Start at zero. If an incident sum exceeds \(2g\), the signs of its summands give a violated linear inequality. Otherwise check \eqref{eq:5.3} and take a violated row if one exists. Return the point if none is violated.

Write a violated inequality as \(v\cdot r\le b\). We need a rational \(U\ge1\) bounding the squared Euclidean norms of all row vectors \(v\). The incident rows have entries bounded by one, and the stationarity rows use bounded Pauli estimates. Evaluating the bounded expansion of §\ref{sec:4.1} on each coordinate direction bounds the derivative entries even for atypical outcomes. The factor \(1/E\) in \eqref{eq:5.3} affects only constant terms. With a fixed rational bound \(C\) on entry magnitudes we can take \(U=\max(1,MC^2)\).

Subtract \((\zeta/U)v\) from the current point and clip the result coordinatewise to the cube. On the true guess, \(v\cdot(r-r_*)\ge\zeta\) by \eqref{eq:5.4}. Before clipping, the squared distance to \(r_*\) decreases by at least \(2\zeta^2/U-(\zeta/U)^2\|v\|_2^2\ge\zeta^2/U\). Clipping cannot increase that distance. Since the initial squared distance is at most \(M\), the procedure must find a passing point on this guess within \(\lceil MU/\zeta^2\rceil+1\) checks. Move on to the next guess if this limit is reached without success.

For fixed \(w,k\) we check polynomially many rows with rational coefficients of polynomial bit length. The derivative uses a fixed number of nested expansions of lists of polynomial size, and §\ref{sec:6} gives rational scores to the stated precision. Given the data, the row vectors and step size are fixed rationals apart from the signs in the incident constraints. Successive updates increase bit lengths at most linearly in the number of steps, so the bit cost is polynomial.

\subsection{Assembling a new estimate}\label{sec:5.4}

Choose one passing solution per site. For each word take the coefficient of \(G+ER\) from the solution at the lowest-index site of its support. The solutions need not agree elsewhere. By \eqref{eq:5.5} the selected coefficient has error at most \(E/8\). Clip it to \([-1,1]\) and set it to zero if its magnitude is at most \(E/8\). Round to the nearest multiple of \(E/8\). The error before rounding is at most \(E/4\), and rounding preserves zero and adds at most \(E/16\) to the error. In the iteration \(E\) is a power of two, so the grid includes both endpoints. The new estimate has error at most \(E/2\) and no spurious terms.

Given \hyperlink{Proposition:5.1}{Proposition 5.1}, we can therefore repeat the same refinement with fresh copies. Section \ref{sec:7.1} combines the costs and failure probabilities of these repetitions.

\section{Simultaneous measurement of the residuals}\label{sec:6}

To prove \hyperlink{Proposition:5.1}{Proposition 5.1} we need estimates of \eqref{eq:4.1} at all sites from the same copies. We sample a radius and a color class of disjoint balls as in Dong and Leng \cite[Algorithm 2]{DongLeng}. The number of colors can grow exponentially with the radius, making any one ball unlikely to be selected. We compensate by sampling a path of overlapping interactions. Only long paths contribute at large radii, and their weights decay rapidly after time ordering and Gaussian averaging. We must still measure any letters of \(Q\) outside the selected ball, even in other components of the graph.

\subsection{Paths from the outer shell to the center of a ball}\label{sec:6.1}

For the site \(x\) of \(B\), let \(V_r(x)\) be the radius-\(r\) ball in the graph of \(G\) and \(G_r\) the sum of terms of \(G\) supported in that ball. Write \(G=\sum_P g_P P\). For a constant \(d\ge2\) we have \(|V_r(x)|\le d^{r+1}\). The telescoping expansion
\begin{equation}\label{eq:6.1}
 \alpha_t^G B=\alpha_t^{G_0}B+
       \sum_{r\ge1}\left(\alpha_t^{G_r}B-\alpha_t^{G_{r-1}}B\right)
\end{equation}
stabilizes since terms on other components commute with all operators on the component of \(x\). For \(r\ge1\) put \(K=G_{r-1}\) and \(V=G_r-K\). By Duhamel's formula the difference at radius \(r\) equals
\begin{equation}\label{eq:6.2}
 i\int_0^t\alpha_{t-s_1}^{G_r}[V,\alpha_{s_1}^K B]\,ds_1 .
\end{equation}

Each term of \(V\) touches the outer shell. To trace its influence towards \(x\), set \(F_A(s)=[A,\alpha_s^K B]\) for a word \(A\). Split \(K\) into \(K_0(A)\), the terms disjoint from \(A\), and \(K_1(A)\), the terms meeting it. In the derivative of \(F_A(s)\), the terms in \(K_0(A)\) commute with \(A\) and contribute \(iL_{K_0(A)}F_A(s)\). Integrating the inhomogeneous equation gives
\begin{equation}\label{eq:6.3}
 F_A(s)=\alpha_s^{K_0(A)}[A,B]
   +i\int_0^s\alpha_{s-u}^{K_0(A)}
       \left[A,\sum_{P\in\Gamma_{K_1(A)}} g_P F_P(u)\right]du .
\end{equation}

Equation \eqref{eq:6.3} specializes Poulin's integral equation \cite[Eq.~(8)]{Poulin} to the generator \(iL_K\) with the commutator order reversed. Barthel and Kliesch \cite[\S\,V, Eqs.~(20)--(25)]{BarthelKliesch} iterate the corresponding norm bound over paths of overlapping supports. We iterate the operator identity before taking norms so that we can sample each path's operator with its phase and measure disjoint balls in parallel.

Expand \(V\) in \eqref{eq:6.2} and iterate \eqref{eq:6.3}. Each term corresponds to a path of length \(\ell\ge1\) specified by words
\[
 A_1\in\Gamma_V,\qquad A_{j+1}\in\Gamma_{K_1(A_j)}
       \quad(1\le j<\ell)
\]
and times \(s_1,\ldots,s_\ell\) ordered from \(t\) toward zero. The scalar factor before integration is \(i^\ell\prod_{j=1}^\ell g_{A_j}\). To form the operator, evolve \([A_\ell,B]\) for \(s_\ell\) under \(K_0(A_\ell)\). For \(j=\ell-1,\ldots,1\), take the commutator with \(A_j\) on the left and evolve for \(s_j-s_{j+1}\) under \(K_0(A_j)\). Finally evolve under \(G_r\) for \(t-s_1\).

The first list has at most \(g d^{r+1}\) words and each later list at most \(gk\). The \(\ell\) commutators contribute at most a factor of two each in norm, while the ordered times occupy volume \(|t|^\ell/\ell!\). This gives absolute convergence for fixed \(t,r\). The same factorial bound with \(\|F_P(u)\|\le2\) makes the remainder vanish.

A nonzero terminal commutator requires \(A_\ell\) to meet \(x\). Consecutive words intersect and any two sites in a word are at most one graph step apart. From a site of \(A_1\) on the outer shell we can therefore reach \(x\) in at most \(\ell\) steps. Thus a nonzero contribution requires
\begin{equation}\label{eq:6.4}
 r\le\ell .
\end{equation}

For fixed positive \(r,\ell\) satisfying \eqref{eq:6.4}, draw each word uniformly from its list. Return zero for an empty list or a vanishing terminal commutator. Expand each commutator by choosing left or right multiplication independently with equal probability and assigning a minus sign to right multiplication. The resulting operator \(U\) on the ball is unitary because the words are unitary and each evolution is a conjugation.

Sort \(\ell\) independent uniform fractions in decreasing order and multiply by \(t\) to sample the times. The signed integration volume is \(t^\ell/\ell!\), also for negative \(t\). Multiply the path scalar by this volume and the chosen signs. To compensate for sampling, multiply also by \(2^\ell\) and all the list lengths. The resulting scalar \(c_{\rm path}\) satisfies
\begin{equation}\label{eq:6.5}
 |c_{\rm path}|\le g d^{r+1}(gk)^{\ell-1}2^\ell |t|^\ell/\ell! .
\end{equation}
The mean of \(c_{\rm path} U\) is exactly the integrated contribution for this path length and radius. For \(\ell=r=0\) take \(U=\alpha_t^{G_0} B\) and scalar one.

\subsection{Measuring inside and outside the selected balls}\label{sec:6.2}

On each copy all sites share a path length, radius, time and product order. Draw the path length \(\ell\ge0\) with probability \(\pi_\ell=2^{-\ell-1}\). For positive \(\ell\), draw \(r\) uniformly from \(1,\ldots,\ell\), and otherwise take \(r=0\). Write \(\pi_{r\mid\ell}\) for this conditional probability. Draw \(t\) from the centered normal density \(q\) of variance two. Choose either product in \eqref{eq:4.1} with equal probability and assign it the respective weight
\[
 h(t)=p(t)\quad\text{or}\quad h(t)=-p(t+i\beta).
\]
The sampling probabilities enter each score through the factor
\begin{equation}\label{eq:6.6}
 \frac{2h(t)}{\pi_\ell\pi_{r\mid\ell}q(t)},\qquad
 \left|\frac{h(t)}{q(t)}\right|
       \le\sqrt2\,e^{\beta^2/2}e^{-t^2/4}.
\end{equation}
The factor two accounts for the choice of product order. The wider time distribution gives the Gaussian decay in the density ratio.

Color the centers so that radius-\(r\) balls of the same color are disjoint. Greedy coloring uses \(N_{\rm col}\le d^{2r+1}\) colors since conflicting centers are within distance \(2r\). Choose one color uniformly. To leave outside letters available for Pauli measurements, activate each ball of that color independently with probability \(1/2\). In every active ball choose a uniform letter at its center and a uniform word \(W\) of weight at most \(k\) inside the ball, including the identity. The number \(N_x\) of such words is at most \(C_k d^{k(r+1)}\). For the chosen letter draw a path as in §\ref{sec:6.1}, independently across active balls.

If path sampling returns zero, assign the ball a zero contribution. Otherwise measure \(WU\) or \(UW\) according to the chosen product order. For either unitary \(V'\), prepare an ancilla in \(|+\rangle\) and apply \(V'\) controlled on \(|1\rangle\). Reading the ancilla in \(X\) or \(Y\) gives a sign with mean \(\operatorname{Re}\omega(V')\) or \(\operatorname{Im}\omega(V')\), respectively. Choose the readout uniformly and multiply the sign by \(2\) or \(2i\), respectively. The complex outcome has magnitude two and mean \(\omega(V')\). Measure sites outside active balls in the independent Pauli bases of §\ref{sec:3.4}.

For a target \(x,B,Q\), split \(Q=Q_{\rm in}Q_{\rm out}\) according to membership in \(V_r(x)\). Use the record only if the ball at \(x\) is active with letter \(B\) and word \(Q_{\rm in}\), and no other active ball meets \(Q_{\rm out}\). Otherwise give this target a score of zero. Conditional on the radius, the selection probability before any path or readout choices is
\begin{equation}\label{eq:6.7}
 p_{\rm use}=\frac{2^{-1-b}}{3 N_{\rm col} N_x},
\end{equation}
where \(b\) counts other balls of the color of \(x\) meeting \(Q_{\rm out}\). The factor \(2^{-1-b}\) requires activation at \(x\) and inactivity at those \(b\) balls, leaving all outside letters available for Pauli measurements. Disjointness gives \(b\le k\) regardless of their distance from \(x\).

Let \(Z_{\rm a}\) denote the complex ancilla outcome and \(Z_{\rm out}\) the inverse-weighted Pauli outcome for \(Q_{\rm out}\), of magnitude at most \(4^k\). On the selected event with a nonzero path contribution, return
\[
 Z_{\rm a} Z_{\rm out}\,
  \frac{c_{\rm path}}{p_{\rm use}}\,
  \frac{2h(t)}{\pi_\ell\pi_{r\mid\ell}q(t)} .
\]
For the given path, the conditional mean of \(Z_{\rm a}Z_{\rm out}\) is \(\omega(QU)\) or \(\omega(UQ)\). Weighting the ancilla measurement effects by their outcomes gives \(Q_{\rm in}U\) or \(UQ_{\rm in}\), while the corresponding operator outside is \(Q_{\rm out}\). Effects on disjoint regions combine by tensor product, and summing over unused outcomes gives the identity elsewhere. Thus the joint moment retains correlations between the ball and the outside letters.

\subsection{Bounded scores and concentration}\label{sec:6.3}

For \(\ell\ge1\), \eqref{eq:6.4}–\eqref{eq:6.7} bound the magnitude of the resulting complex score by
\begin{equation}\label{eq:6.8}
 C^\ell \frac{|t|^\ell e^{-t^2/4}}{\ell!}
   \le C^\ell \frac{(2\ell/e)^{\ell/2}}{\ell!}
   \le (C'/\sqrt\ell)^\ell .
\end{equation}
Indeed, the costs of coloring, word selection and inverse weighting for path length and radius grow at most exponentially in \(\ell\). The time factor peaks at \(|t|=\sqrt{2\ell}\), and the last inequality uses \(\ell!\ge(\ell/e)^\ell\). The score for a path of length zero is also uniformly bounded.

Absolute integrability now justifies averaging over all choices. Selection cancels the reciprocal of \eqref{eq:6.7}, averaging over paths restores the ordered integral, and \eqref{eq:6.6} restores the sums over path lengths and radii and the two time integrals. Thus each target score has mean \(S_G(Q,B)\).

One record supplies a score for every target. Scores within a record can be correlated, but records from different copies are independent. Hoeffding's inequality for the real and imaginary parts and a union bound over \(O_k(n^{k+1})\) targets give \eqref{eq:5.1}, reserving half the error budget for implementation.

\subsection{Implementing the measurements with polynomially many gates}\label{sec:6.4}

The ideal measurement uses paths of unbounded length and continuous random times. To implement it with a worst-case cost bound, fix a constant \(M_0\ge1\) bounding every ideal score by §\ref{sec:6.3}. We allow bias at most \(\eta/16\) per record, uniformly over targets, for each of the two cutoffs, time rounding, finite sampling, scalar evaluation and circuit synthesis.

Write \(u=\log(2/\eta)\). Return zero if
\begin{equation}\label{eq:6.9}
 \ell>L=\left\lceil C_1u/\log(2+u)\right\rceil
       \quad\text{or}\quad |t|>T=C_2\sqrt u .
\end{equation}
By \eqref{eq:6.8}, for sufficiently large \(C_1\) every path longer than \(L\) has score of magnitude at most \(\eta/16\), since \(\ell\log\ell\) then exceeds a large constant times \(u\). The normal tail estimate and the uniform score bound show that the time cutoff adds at most \(\eta/16\) in bias for sufficiently large \(C_2\). Integer upper bounds within an additive constant of the cutoffs suffice. For the geometric draw stop after \(L+1\) consecutive continuation bits and return zero in that case. Each retained ball has at most \(\min(n,d^{L+1})\) qubits, giving \eqref{eq:2.4} at tolerance \(\eta\). Graph construction, coloring, listing the words in each ball and scoring all targets take polynomial time.

Rounding the times changes both the measured unitary and the scalar multiplying the outcome. Couple each retained continuous variable to its rounded value on a mesh. Sorting the fractions preserves the maximum error bound, so rounding the time and fractions at spacing \(\Delta\) changes each ordered time by \(O((1+T)\Delta)\). Each generator in a ball has norm at most \(gn\), and a path uses \(O(L+1)\) evolutions. Telescoping the unitaries over at most \(n\) active balls bounds the operator norm change of the entire circuit by \(O(gn^2(L+1)(1+T)\Delta)\).

The time-dependent scalar in the score also has a polynomially bounded derivative. Differentiating \(t^\ell\) gives \(\ell t^{\ell-1}\) for positive path lengths. The derivative of the density ratio has magnitude at most \(|t|/2+\beta\) times the magnitude of the ratio. Gaussian maximization as in \eqref{eq:6.8} at the adjacent powers bounds both contributions.

An operator norm error \(e\) in a unitary changes the law of any subsequent measurement by at most \(e\) in total variation, as seen by purifying the input and bounding the distance between output vectors. Thus the mean of a fixed score changes by at most \(2M_0 e\). Together with the scalar derivative bound this gives an inverse-polynomial mesh with rounding bias at most \(\eta/16\).

Use dyadic approximations for the probabilities of the rounding bins and the choices from finite lists. Compute normal bin probabilities by quadrature on the truncated interval using the bounded derivative of the density, assigning the tail to the zero output. Couple each draw conditional on agreement of the preceding draws. The sum of worst conditional total variation errors then bounds the probability of any disagreement. With polynomially many bins and draws, inverse-polynomial precision keeps this sum below \(\eta/(32M_0)\). We still score the record with the ideal inverse weights at the rounded times, so the score bound holds and the bias is at most \(\eta/16\).

Round the complex score to rational components with absolute error at most \(\eta/16\) in the complex value. List lengths, powers, factorials and products of the known rational coefficients have polynomial bit length. The remaining exponential and trigonometric functions have polynomially bounded arguments, so Taylor expansion to the required precision takes polynomially many bits and terms.

It remains to synthesize the controlled evolutions. For a Hamiltonian with absolute coefficient sum \(A_0\le gn\), the first-order product formula with \(N\) steps at time \(s\) has error at most \(C s^2 A_0^2/N\). For two summands, integrating the difference between the conjugated and original generators bounds the single-step error by half the squared step length times the norm of their commutator. Adding summands successively and telescoping the \(N\) unitary steps gives the stated bound. Coherent control preserves this bound. A rotation \(e^{isP}\) conditioned on control value one is the product
\[
 e^{is I\otimes P/2}\,e^{-is Z\otimes P/2}.
\]
Hadamard, phase \(\operatorname{diag}(1,i)\) and controlled-NOT gates reduce a Pauli rotation to a \(Z\) rotation by changing bases and accumulating the parity of its support. The same gates implement controlled Pauli words exactly.

To approximate the remaining rotations, add the fixed single-qubit gates \(e^{\pm 2\pi i\sqrt2 Z}\). For each integer \(m\ge2\), the pigeonhole principle gives \(1\le j\le m\) with \(j\sqrt2\) within \(1/m\) of an integer. The distance is at least \(1/(4m)\) since \(|2j^2-p^2|\ge1\) for the nearest integer \(p\). Multiples of this step cover the circle to error \(O(1/m)\) using at most \(O(m^2)\) applications of the fixed gates. Searching these powers at that accuracy suffices to approximate any required rotation to inverse-polynomial error in polynomial time.

Allow \(\eta/(64M_0)\) for the sum of product-formula errors over the circuit. This fixes a polynomial number of rotations, among which we divide a further \(\eta/(64M_0)\) in operator norm error. Telescoping the unitaries bounds the circuit error by \(\eta/(32M_0)\), so the mean of each unrounded score changes by at most \(\eta/16\). Together the six allowances give bias at most \(\eta/2\), with implemented scores bounded by \(M_0+1\). Applying §\ref{sec:6.3} to these scores proves \hyperlink{Proposition:5.1}{Proposition 5.1}. \(\square\)

\section{Total cost and the matching lower bound}\label{sec:7}

\subsection{Allocating the failure probability across refinements}\label{sec:7.1}

For the upper bound take \(\epsilon,\delta\) to be the rounded tolerances of §\ref{sec:2}. Rounding changes the budget by at most a constant factor. With \(E_0\) from §\ref{sec:5.1}, set \(E_j=2^{-j}E_0\) and stop at the first \(m\ge0\) with \(E_m\le\epsilon\). Obtain the initial estimate by §\ref{sec:3} with failure allowance \(\delta/2\). Among the refinements we assign the largest failure allowances to the final steps, where extra confidence costs the most copies. For \(j<m\), refine at error \(E_j\) using fresh copies and failure allowance
\[
 \gamma_j=\delta\,2^{-(m-j+1)}.
\]
Conditional on any history of successful steps, the current estimate is fixed and satisfies the hypotheses of §\ref{sec:5}. By §§\ref{sec:5}–\ref{sec:6} the next estimate has error at most \(E_{j+1}\) and no spurious terms except with probability at most \(\gamma_j\). Including initialization, the failure allowances sum to at most \(\delta\), proving \eqref{eq:2.2}.

The initial cost is \(O(\log(2n/\delta))\). Each refinement costs
\[
 O\!\left(E_j^{-2}\big[\log(2n/\delta)+m-j\big]\right)
\]
copies. Since \(E_j^{-2}=4^{-(m-j)}E_m^{-2}\), the series in \(m-j\) is summable even with its linear factor. For \(m>0\) we have \(E_m>\epsilon/2\), giving the upper bound in \eqref{eq:2.3} without an extra logarithm in the precision. For \(m=0\) the initial estimate suffices. Each application of \hyperlink{Proposition:5.1}{Proposition 5.1} uses tolerance \(\eta=E_j a/8\) at least a constant times \(\epsilon\), so \eqref{eq:6.9} gives \eqref{eq:2.4} after enlarging its constant.

The fixed grid in §\ref{sec:3} and rounding in §\ref{sec:5.4} keep all estimated coefficients rational with bit lengths \(O(1+\log(1/\epsilon))\). If no candidate passes at some site or an assembled list violates \eqref{eq:2.1}, stop and return zero. These checks never fail on successful histories. On all others they ensure that every measurement still uses a bounded-degree estimate. The search limits in §\ref{sec:5.3} and circuit bounds in §\ref{sec:6.4} therefore give polynomial worst-case classical and quantum costs.

\subsection{A lower bound from independent fields}\label{sec:7.2}

Dong and Leng \cite[Theorem 31 and \S\,D.2]{DongLeng} obtain a matching lower bound from independent one-qubit fields, with explicit temperature dependence, for \(n\ge2\), \(\epsilon<1/4\) and \(\delta\le1/4\). We give a direct proof covering the full range of \hyperlink{Theorem:2.1}{Theorem 2.1}, including a single spin and success probabilities arbitrarily close to one half.

In the independent-field model of §\ref{sec:1} take
\[
 H=b\sum_{x=1}^n s_x Z_x,\qquad
 b=\min(1,2\epsilon),\qquad
 s_x\in\{-1,1\}
\]
with independent uniform signs. This family is allowed for all \(k,g\ge1\). Since \(b>\epsilon\), success identifies every sign. The states are diagonal in a common basis, so we can simulate any joint measurement of \(N\) copies by drawing their basis strings and sampling the outcome conditional on those strings. We may therefore give the estimator the entire classical record.

The prior and likelihood both factor over sites. Thus the posterior maximizer chooses each sign separately, and the optimal probability of recovering all signs is \((1-p_N)^n\), where \(p_N\) is the one-site Bayes error. To bound this error, write \(F(p,q)=\sum_z\sqrt{p(z)q(z)}\) for classical affinity and \(\operatorname{TV}(p,q)=\tfrac12\sum_z|p(z)-q(z)|\) for total variation distance. For equal priors,
\begin{equation}\label{eq:7.1}
 p_{\rm err}=\tfrac12(1-\operatorname{TV}(p,q))
       \ge \tfrac12\left(1-\sqrt{1-F(p,q)^2}\right)
       \ge F(p,q)^2/4 .
\end{equation}
The first inequality follows by applying Cauchy–Schwarz to the difference and sum of the two square roots. For the two one-spin laws \(p_\pm(z)=e^{\mp\beta bz}/(2\cosh(\beta b))\), \(z=\pm1\), the affinity is \(\operatorname{sech}(\beta b)\). Affinities multiply under independent sampling, so \(\log\cosh t\le t^2/2\) gives
\[
 p_N\ge\tfrac14\operatorname{sech}(\beta b)^{2N}
      \ge\tfrac14 e^{-4N\beta^2\epsilon^2}.
\]
Uniform success probability at least \(1-\delta\) forces \(p_N\le-\log(1-\delta)/n\le2\delta/n\). Thus \(4N\beta^2\epsilon^2\ge\log(n/(8\delta))\). For \(n/\delta\ge128\) the right side is at least \(\tfrac12\log(2n/\delta)\).

For bounded \(n/\delta\), the required success probability may be only slightly above \(1/2\). Guessing the sign of a single field already succeeds half the time. When \(\epsilon\le1/3\), we instead give a single field the three equiprobable values \(-3\epsilon,0,3\epsilon\). Their accuracy intervals are disjoint. If all three data laws were the zero-field law, any decision rule would have average success probability at most \(1/3\). The true laws increase this bound by at most their maximum total variation distance from the zero-field law. For a field \(h\) the single-copy affinity with the zero-field law is
\[
 \frac{\cosh(\beta h/2)}{\sqrt{\cosh(\beta h)}}\ge e^{-(\beta h)^2/4}.
\]
By the variation bound in \eqref{eq:7.1}, the \(N\)-copy distance is at most \(|\beta h|\sqrt{N/2}\). A success probability above \(1/2\) thus requires \(1/2<1/3+3\beta\epsilon\sqrt{N/2}\), giving \(N\ge c_\beta\epsilon^{-2}\). For \(\epsilon>1/3\) even distinguishing the two signs requires at least one copy. Since \(\log(2n/\delta)\) is bounded when \(n/\delta<128\), these bounds complete the proof of \hyperlink{Theorem:2.1}{Theorem 2.1}. \(\square\)

The optimal copy rate is the same for independent fields and for the full class, but the initial search can make our algorithm much slower than the independent-field estimator. The results compared here leave open whether product measurements alone can attain this copy rate with polynomial processing on every graph in \eqref{eq:2.1}. The dependence of both costs on inverse temperature also warrants separate analysis.

\par\medskip
\begingroup\interlinepenalty=10000
\noindent\textbf{Research and writing.} The author, principal creator and maintainer of \href{https://dirac.run/}{Dirac}, set the project’s broad research goals. AI agents using Dirac and OpenAI Codex helped formulate questions, develop and check mathematical arguments, conduct computational investigations, review the literature and write this paper. Some research proceeded autonomously. This preprint has not undergone journal peer review.\par
\endgroup
\small
\let\originalbibliography\thebibliography
\renewcommand{\thebibliography}[1]{\originalbibliography{#1}\setlength{\itemsep}{3pt}}
\bibliographystyle{plain}
\bibliography{references}
\end{document}